\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=29mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={Hilbert threshold embeddings imply metric cotype two}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\title{Hilbert threshold embeddings imply metric cotype two}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We prove that a metric space admitting a threshold embedding into
Hilbert space with constant $D$ has metric cotype two with constant at
most $20D$. This answers Question~1.14 of Ding, Lee and Peres.
For each map of a discrete torus we use one threshold. Conditional
averages in the Hilbert target control variation along coordinate lines.
We move the endpoints of a long jump together inside a small box to
handle lines on which a single short step could cross the threshold.
The proof uses only finite averages.
\end{abstract}

\section{Statement}

Let $(X,d)$ be a metric space and let $D\ge 1$. Suppose that for every
$t>0$ there is a map $p_t$ into a real Hilbert space $H$ satisfying
\begin{equation}\label{eq:threshold}
 \norm{p_t(u)-p_t(v)}\le d(u,v),\qquad
 d(u,v)\ge t \ \Longrightarrow\
 \norm{p_t(u)-p_t(v)}\ge t/D
 \qquad(u,v\in X).
\end{equation}
We use the normalization in the proof of \cite[Theorem~3.1]{DLP}.
The argument also works if the target varies with $t$, and a complex
Hilbert target may be viewed as a real one.

Write $\T_m^n=(\Z/m\Z)^n$ and $C=\{-1,0,1\}^n$.
All expectations are uniform, with independent variables unless specified.
Write $e_j$ for the $j$th coordinate vector.
\begin{theorem}\label{thm:main}
Under \eqref{eq:threshold}, for every positive integer $n$ there is
a positive even integer $m$ such that every $f:\T_m^n\to X$ satisfies
\begin{equation}\label{eq:cotype}
 \sum_{j=1}^n \E_{x\in\T_m^n}
 d\big(f(x+\tfrac m2 e_j),f(x)\big)^2
 \le (20D)^2 m^2
 \E_{x\in\T_m^n,\,\varepsilon\in C} d(f(x+\varepsilon),f(x))^2 .
\end{equation}
In fact, put $U=3^n$ and $q=2nU$. One may take $m=qr$ for any integer
$r\ge 32D^2 U q^{n+1}$.
\end{theorem}

This is metric cotype two as defined in \cite[Definition~1.1]{MN}.
It answers \cite[Question~1.14]{DLP} in the affirmative. We make no
claim of optimality for the size of $m$. Its freedom to depend on $n$
is useful here. We take $r$ large enough that even within a box of
relative volume $q^{-n}$, at least half the starting points of a
coordinate path have small accumulated local error.

\section{Hilbert averages and coordinate paths}

Fix a torus, a map $f$, and a threshold $t>0$. Set $F=p_t\circ f$.
Use the unnormalized local sum $B$ and the normalized short-step energy $S$
given by
\[
 B(x)=\sum_{\varepsilon\in C}d(f(x+\varepsilon),f(x))^2,\qquad
 S=U^{-1}\E_x B(x).
\]
For each $j$ put $G_j(x)=\E[F(x+\varepsilon)\mid\varepsilon_j=0]$
and $V_j(x)=\norm{G_j(x+e_j)-G_j(x)}^2$.

\begin{lemma}\label{lem:smooth}
For every $x$ and $j$ one has $\norm{G_j(x)-F(x)}^2\le B(x)$, and
\[
 \sum_{j=1}^n V_j(x)\le 6B(x)/U.
\]
\end{lemma}
\begin{proof}
The first inequality follows from convexity and the Lipschitz bound.
Let $\chi_j(\varepsilon)=\mathbf 1_{\{\varepsilon_j=1\}}-
\mathbf 1_{\{\varepsilon_j=0\}}$. These functions are orthogonal and
have mean zero and squared norm $2/3$ under the uniform probability on $C$.
For $h(\varepsilon)=F(x+\varepsilon)-F(x)$ put
$w_j=\E_\varepsilon \chi_j(\varepsilon)h(\varepsilon)$.
Conditioning on $\varepsilon_j$ gives
$3w_j=G_j(x+e_j)-G_j(x)$. Expanding the square yields
\[
 0\le \E_\varepsilon\norm{h(\varepsilon)
 -\tfrac32\sum_j\chi_j(\varepsilon)w_j}^2
 =\E_\varepsilon\norm{h(\varepsilon)}^2-\tfrac32\sum_j\norm{w_j}^2.
\]
Since $\E_\varepsilon\norm{h(\varepsilon)}^2\le B(x)/U$, this proves
the second inequality.
\end{proof}

Let $N=m/2$ for even $m$ and fix $j$. Denote the square of a long jump by
$J_j(x)=d(f(x+Ne_j),f(x))^2$. Define
\[
 W_j(x)=\frac{16D^2}{t^2}\sum_{k=0}^{N} B(x+ke_j),\qquad
 A_j(x)=2t^2+32D^2N\sum_{k=0}^{N-1}V_j(x+ke_j).
\]

\begin{lemma}\label{lem:path}
If $W_j(x)\le1$, then $J_j(x)\le A_j(x)$.
\end{lemma}
\begin{proof}
Write $x_k=x+ke_j$, $u_k=f(x_k)$, and $v_k=G_j(x_k)$.
Since $B(x_k)\le t^2/(16D^2)$, Lemma~\ref{lem:smooth} gives
$\norm{v_k-p_t(u_k)}\le t/(4D)$. Also $d(u_k,u_{k+1})\le t/(4D)$
for $k<N$, by the summand for $e_j$ in $B(x_k)$.
Whenever $d(u_a,u_b)\ge t$, the threshold condition and the two
endpoint errors therefore give $\norm{v_a-v_b}\ge t/(2D)$.

Start at $a=0$ and take the first later index $b\le N$ with
$d(u_a,u_b)\ge t$, restarting at $b$ until no such index exists.
Each completed segment satisfies
\[
 d(u_a,u_b)\le 2t\le 4D\norm{v_a-v_b}
 \le 4D\sum_{k=a}^{b-1}\norm{v_{k+1}-v_k}.
\]
Indeed, the distance just before the crossing is less than $t$ and the
last step costs at most $t$. The remaining segment has endpoint distance
less than $t$. Consequently
\[
 d(u_0,u_N)\le t+4D\sum_{k=0}^{N-1}\norm{v_{k+1}-v_k}.
\]
Squaring and applying Cauchy--Schwarz proves the claim.
\end{proof}

\section{Moving both endpoints}

For $1\le r\le m$ let $P=\{0,\ldots,r-1\}^n\subseteq\T_m^n$.
Two estimates explain the choice of this set.
First, for every $b\in P$,
\begin{equation}\label{eq:move}
 \E_x d(f(x+b),f(x))^2\le r^2 U S .
\end{equation}
Indeed, take $r$ steps with the $i$th coordinate of step $k$ equal to
$\mathbf 1_{\{k<b_i\}}$ for $0\le k<r$. Each step belongs to $C$.
Its expected squared length in $X$ is at most $\E_x B(x)=US$ by
translation invariance. The triangle inequality and Cauchy--Schwarz
give \eqref{eq:move}. Second, for every $x$, nonnegativity gives
\begin{equation}\label{eq:mass}
 \E_{b\in P}W_j(x+b)
 \le (m/r)^n \E_y W_j(y)
 = (m/r)^n\,\frac{16D^2(N+1) U S}{t^2}.
\end{equation}

\begin{lemma}\label{lem:transfer}
If the right side of \eqref{eq:mass} is at most $1/2$, then
\[
 \E_x J_j(x)\le 12r^2 U S+12t^2+192D^2 N^2 \E_x V_j(x).
\]
\end{lemma}
\begin{proof}
Write $y=x+b$ and $L(x,b)=d(f(x+b),f(x))^2$. We have
\begin{equation}\label{eq:transfer}
 J_j(x)\le W_j(y)J_j(x)
     +3\big(L(x,b)+L(x+Ne_j,b)+A_j(y)\big).
\end{equation}
If $W_j(y)>1$ the first term suffices. Otherwise, travel from $x$ to
$y$, then to $y+Ne_j$, then back to $x+Ne_j$. Apply the triangle
inequality in $X$, bound the square of a sum of three terms by three
times the sum of their squares, and use Lemma~\ref{lem:path} at $y$.
Averaging \eqref{eq:transfer} over $b$ at fixed $x$ bounds the contribution
of the first term by $J_j(x)/2$. Averaging also over $x$ and using
\eqref{eq:move} yields
\[
 \tfrac12\E_x J_j(x)\le 6r^2US+3\E_y A_j(y).
\]
Translation invariance gives the result upon expanding $A_j$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Use $U,q,r,m$ as in the statement, so $m$ is even and $N+1\le m$.
Choose any $s>0$ with $s^2\ge S$ and put $t=rs$. The right side of
\eqref{eq:mass} is at most
\[
 q^n\frac{16D^2mU}{r^2}=\frac{16D^2Uq^{n+1}}r\le\tfrac12.
\]
Sum Lemma~\ref{lem:transfer} over $j$ and use Lemma~\ref{lem:smooth}.
This gives
\begin{align*}
 \sum_j\E_x J_j(x)
 &\le 12nr^2US+12nr^2s^2+1152D^2N^2 S\\
 &\le (24nUr^2+288D^2m^2)s^2
 \le (20D)^2m^2s^2 .
\end{align*}
The last step uses $m=2nUr$ and $D\ge1$.
Taking the infimum over the allowed $s$ proves \eqref{eq:cotype},
including $S=0$.
\end{proof}

\section*{Scope of the formalization}
The accompanying Lean~4 project formalizes the metric cotype assertion
of Theorem~\ref{thm:main} with constant $20D$. Its entry point is
\texttt{Threshold.ding\_lee\_peres}. It uses an arbitrary real inner
product space for the target and does not require completeness. The
three digits $0,1,2$ encode $0,1,-1$, respectively.

\paragraph{AI disclosure.}
Siyuan Li set the research goals and acceptance criteria.
OpenAI Codex with GPT models developed all proofs, wrote the manuscript
and the Lean code, and conducted the internal reviews.
There has been no independent human verification.

\end{document}